\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Joint winding numbers and root covers of divisor phases},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathcal P}
\newcommand{\ii}{\mathrm i}

\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\wind}{wind}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the twenty-eighth paper in the series \emph{Complex Geometry of Integers}.}
\title[Winding numbers and root covers of divisor phases]{Joint winding numbers and root covers of divisor phases}
\begin{document}
\begin{abstract}
We determine all simultaneous windings of ratios of normalized divisor
sums along one loop in the complex exponent. Shared factors define
a bipartite graph. Its alternating cycle equations describe the
entire lattice of relative windings. We prove realizability by
separating simple zeros on a torus of prime phases and returning
to the original one-parameter family. For comparisons restricted
to a partition, a cycle matrix determines the least root order
needed to recover all unrestricted root multipliers of a given order.
For every even target order the minimum number of centres permitting
a strict increase is four. We classify all such four-centre cases.
For twelve composite centres with prime neighbours at distance sixty,
the least order for recovering sixth-root multipliers rises from six
to eighteen and then to thirty-six before recovery becomes impossible.
Products of monodromy differences in a triangular system realize the
two comparison rules.
\end{abstract}
\maketitle

\section{Divisor phases and their winding lattice}

For a positive composite integer $m$ put
\begin{equation}\label{def}
 b_t(m)=\sum_{\substack{dj=m\\d,j\ge2}}
          \exp\bigl(\ii t\log(d/j)\bigr),\qquad
 F_m(t)=\frac{b_t(m)}{\tau(m)-2},
\end{equation}
where $\tau$ counts positive divisors. The ordered pairs in the sum
give an even entire function, real on the real axis, with $F_m(0)=1$.
In terms of the generalized divisor sum \cite[(27.2.10)]{DLMF},
\[
 b_t(m)=m^{-\ii t}\sigma_{2\ii t}(m)-2\cos(t\log m).
\]
Removing the two extreme divisors introduces relations between
different centres. For instance, if $p$ and $q$ are distinct primes,
then $F_{p^3q}=F_{p^4}F_{pq}$. We determine all the resulting
constraints on the winding numbers of the ratios.

Let $E$ be a nonempty finite set of positive composite integers.
In the strip $|\Im t|<1$ remove all zeros of the $F_m$ for $m\in E$,
and denote the resulting domain by $\Omega$. The deleted set is
locally finite and $\Omega$ is path connected. Fix $o\in E$.
For a piecewise smooth loop $\gamma$ in $\Omega$ based at zero write
\begin{equation}\label{wind}
 w_m(\gamma)=\wind_\gamma(F_m/F_o),\qquad
 \wind_\gamma(f)=\frac1{2\pi\ii}\int_\gamma\frac{f'(t)}{f(t)}\,\dd t .
\end{equation}
All ratios use the same loop. In particular $w_o=0$.

\subsection*{Four centres and a lost sign}
Take $E=\{14,26,56,104\}$. The arrays give the four factorizations
and the corresponding functions from \eqref{def}.
\[
\begin{array}{c|cc}
 & 7 & 13\\ \hline
 2   & 14 & 26\\
 2^3 & 56 & 104
\end{array}
\qquad
\begin{array}{c|cc}
 & 7 & 13\\ \hline
 2   & F_{14} & F_{26}\\
 2^3 & F_{16}F_{14} & F_{16}F_{26}
\end{array}
\]
Each centre also has prime neighbours at distance
three, namely $(11,17)$, $(23,29)$, $(53,59)$ and $(101,107)$,
so the system of Section~\ref{connection} applies.

Set $x=\wind_\gamma(F_{16})$ and $z=\wind_\gamma(F_{14}/F_{26})$.
With reference $26$ the four windings in increasing order are
$(z,0,x+z,x)$. Every integer pair $(x,z)$ occurs by
Lemma~\ref{indep}. Comparison within residue classes modulo five
pairs the opposite corners, giving precisely
\begin{equation}\label{twoobs}
 u=\wind_\gamma(F_{104}/F_{14})=x-z,\qquad
 v=\wind_\gamma(F_{56}/F_{26})=x+z.
\end{equation}
The integers $u,v$ determine $x=(u+v)/2$ and $z=(v-u)/2$.
Continuation of an $n$th root of a ratio with winding $w$
multiplies it by $\exp(2\pi\ii w/n)$. For $x=z=1$ we obtain
$(u,v)=(0,2)$. Both observed square roots return to their initial
values, while a square root of $F_{104}/F_{26}$ changes sign.

Fourth roots give $u,v$ modulo four, hence $x,z$ modulo two.
Conversely, traversing this loop $m/\gcd(m,2)$ times makes both
observed $m$th-root multipliers trivial. Recovery of the sign then
requires $m/\gcd(m,2)$ to be even, or $4\mid m$.
Refining the modulus to $45$ leaves only the pair $14,104$.
The same loop has $u=0$ and $x=1$, so even the remaining integer
winding fails to determine the sign. Corollary~\ref{small} shows
that four is the smallest number of centres for which recovery
is possible but requires a higher root order.

\subsection{The graph}
Use a left constant vertex $0_L$ and a right constant vertex $0_R$.
For $a\ge2$ and distinct primes $p,q$ write
\[
 U(p,a)=\frac{\sin(at\log p)}{a\sin(t\log p)},\qquad
 C(p,q)=\cos(t\log(p/q)).
\]
Fill in the removable singularities of $U$ by continuity. For the
integers in the last row of Table~\ref{graph} put $V(m)=F_m$.
Introduce one vertex per distinct label on its indicated side,
with $C(p,q)=C(q,p)$. Every $m\in E$ supplies one edge.

\begin{table}[ht]
\centering
\caption{The bipartite multigraph of $E$. Both constant vertices carry
the function $1$.}\label{graph}
\begin{tabular}{@{}llll@{}}
\toprule
Centre & Left vertex & Right vertex & $F_m$\\
\midrule
$p^2$ & $0_L$ & $0_R$ & $1$\\
$p^{a+1}$ & $U(p,a)$ & $0_R$ & $U(p,a)$\\
$pq$ & $0_L$ & $C(p,q)$ & $C(p,q)$\\
$p^a q$ & $U(p,a)$ & $C(p,q)$ & $U(p,a)C(p,q)$\\
All others & $0_L$ & $V(m)$ & $V(m)$\\
\bottomrule
\end{tabular}
\end{table}

For a prime power, a geometric sum gives the stated sine quotient.
For $p^a q$, with $x=t\log p$ and $y=t\log q$, the numerator is
\[
 2\cos y\,\frac{\sin((a+1)x)}{\sin x}-2\cos(ax+y)
    =2\cos(x-y)\frac{\sin(ax)}{\sin x}.
\]
The normalization is $2a$. This identity includes $pq$ at $a=1$.
The centres in the last row of Table~\ref{graph} have at least three distinct prime factors or
exactly two with both exponents at least two.

Let $v$ be the number of vertices and $c$ the number of connected
components, counting any isolated constant vertices in both numbers.
A pair of parallel edges forms a cycle of length two.

\begin{theorem}\label{main}
The vectors $w(\gamma)$ are exactly the integer assignments to the
edges with $w_o=0$ and
\begin{equation}\label{cycles}
 \sum_{j=1}^{2l}(-1)^j w_{m_j}=0
\end{equation}
for every cycle with consecutive edges $m_1,\ldots,m_{2l}$.
This lattice is saturated in $\{w\in\Z^E:w_o=0\}$ and has rank
$r_0=v-c-1$.

For $n\ge2$ the smallest degree of a connected cover of $\Omega$
on which all the ratios admit single-valued $n$th roots is $n^{r_0}$.
The cover parametrizing all choices of roots of $F_m/F_o$ for $m\ne o$
has $n^{|E|-1-r_0}$ connected components.
\end{theorem}

\subsection{Scope and related work}
The analytic issue is the realization of all integral windings of
the vertex functions. Almost periodicity provides a classical
framework for zeros and mean motion of exponential sums
\cite{JT}. Here the local shapes of the individual zero sets allow
us to assign windings independently, even for factors that share
every zero of one of them. Section~\ref{zeros} proves this step.
The graph then gives the exact integral image. The strip can be
replaced in this argument by any open horizontal strip containing
the real axis.

The covering-space correspondence \cite[Theorem~1.38]{Hatcher}
and Smith normal form \cite{Stanley} convert this image into finite
root data. Section~\ref{partition} treats ratios within any prescribed
partition. In Section~\ref{connection} we obtain the ratios from
a parameter-dependent version of the divisor system in
\cite[\S5.1]{Hao}. The parameter loop acts on functions of several
based monodromy matrices. The conjugacy class of an individual
local monodromy matrix contains less information.
Section~\ref{examples} gives two finite arithmetic applications.

\section{Independent winding at the vertices}\label{zeros}

\begin{lemma}\label{indep}
Take any finite list of distinct labels $U(p,a), C(p,q),V(m)$
as defined in Table~\ref{graph}. On the strip with the zeros of these
functions removed, the homomorphism of based loops to their joint
winding numbers has image the full integer lattice. Small circles
about real zeros, joined to the base point by paths, suffice to
generate the image.
\end{lemma}

\begin{proof}
It suffices to prove that every nonempty sublist contains a function
with a simple real zero at which all other members of this sublist are
nonzero. The use of sublists is essential. For example,
$U(p,4)=U(p,2)\cos(2t\log p)$.

\smallskip\noindent
\textit{Prime coordinates.}
List the primes involved as $p_1,\ldots,p_s$. Temporarily replace
$t\log p_j$ by independent real angles $\theta_j$ on
$\T^s=(\R/2\pi\Z)^s$. All the functions are trigonometric
polynomials in these angles. For $V(m)$ let $a_j$ be the exponent
of $p_j$ in $m$. Its unnormalized expression is
\begin{equation}\label{full}
 G_m(\theta)=
 \prod_j\frac{\sin((a_j+1)\theta_j)}{\sin\theta_j}
       -2\cos\left(\sum_j a_j\theta_j\right).
\end{equation}
Indeed the first term sums all ordered factorizations, including the
two extreme ones.

Choose a prime $p$ occurring in the sublist. Vary its angle $x$
from zero and set the other angles to zero. Functions omitting $p$
remain equal to one. The first positive zeros of $U(p,a)$ and
$C(p,q)$ occur at $\pi/a$ and $\pi/2$, respectively, and are simple.
For a $V(m)$ containing $p$, let $a$ be the exponent of $p$ and put
$L=\prod_{p_j\ne p}(1+a_j)$. In these cases $L\ge3$. The restriction
of \eqref{full} is
\[
 g(x)=L\frac{\sin((a+1)x)}{\sin x}-2\cos(ax).
\]
For $a=1$ this is $2(L-1)\cos x$. For $a\ge2$ and $0<x<\pi/a$,
\[
 g(x)=\sin(ax)\bigl((L-2)\cot(ax)+L\cot x\bigr).
\]
The bracket decreases strictly from $+\infty$ to $-\infty$ and has
value $2\cot(\pi/(a+1))>0$ at $\pi/(a+1)$. The first positive
zero $\xi$ is therefore simple and satisfies
\begin{equation}\label{loc}
             \frac{\pi}{a+1}<\xi<\frac{\pi}{a}.
\end{equation}
The intervals in \eqref{loc} are disjoint and contain no reciprocal
integer multiple of $\pi$. The root determines $a$ and also $L$,
since the bracket is affine in $L$ and its coefficient at $\xi$
is nonzero. Indeed if the coefficient vanished, the equation
would give $\cot(a\xi)=\cot\xi=0$, impossible for $\xi<\pi/2$.

\smallskip\noindent
\textit{Separating tied roots.}
Take the smallest first positive zero among all functions involving
$p$, again denoted by $\xi$. Every member vanishing there has a
smooth zero set given locally by a graph of $x$ over the other
angles. We show that the gradients of these graphs are distinct.
For $\xi<\pi/2$ a tie can involve only functions $V(m)$ with
identical $a,L$. At the point in question their derivatives in the
remaining coordinates in \eqref{full} are
$2a_j\sin(a\xi)$, while the derivative $g'(\xi)$ is common and
nonzero. The vectors of remaining exponents distinguish the integers.

For $\xi=\pi/2$ the gradients of the graphs for $U(p,2)$ and
$C(p,q)$ are zero and the unit vector at $q$, respectively. The
gradient for $V(m)$ is $(a_j)_{p_j\ne p}/(L-1)$, with at least two
nonzero entries since $a=1$. Two such vectors could agree for
different integers only if their numerators were proportional,
say by a factor $h>1$ after exchanging them. Expansion of the
product gives
\[
 \prod_{p_j\ne p}(1+h a_j)-1
    >h\left(\prod_{p_j\ne p}(1+a_j)-1\right)
\]
because some quadratic term is positive. This excludes equality.
A small perturbation in a direction avoiding the finitely many
hyperplanes perpendicular to gradient differences separates all
tied graphs. We have thus found an open smooth piece of a zero
hypersurface near which only one member of the sublist vanishes.

\smallskip\noindent
\textit{Return to the single parameter.}
Write $\lambda=(\log p_1,\ldots,\log p_s)$. The line
$\theta+t\lambda$ is dense for every starting point. In fact
$u\cdot\lambda\ne0$ for $0\ne u\in\Z^s$ by unique factorization,
so the time average of each nonconstant Fourier character tends
to zero. Uniform approximation by trigonometric polynomials gives
the density assertion.

The line field with direction $\lambda$ is transverse to the
chosen piece at some point. Otherwise a short line segment would
lie in it by uniqueness of integral curves. Real analyticity along
that line would force the trigonometric polynomial to vanish along
the entire dense line and hence at the origin. At a transverse
point choose a short segment in the direction $\lambda$ with
opposite signs at its ends, nonvanishing directional derivative
throughout and no zeros of any other member. These properties
persist for nearby starting points. Density places such a segment
on the original line $t\lambda$. It gives the required simple
real zero.

\smallskip\noindent
\textit{Integral generation.}
Remove the selected function and repeat. Circle each chosen zero
positively in the complex $t$-plane, with radius small enough to
exclude every other zero of the original list. A previously removed
function may also vanish at the centre. Paths to the small circles
and back can avoid all the zeros. By the argument principle the
matrix of windings in order of selection is triangular over $\Z$
with diagonal one. Concatenation and reversal of loops give all
integer combinations of its columns.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Orient every edge from left to right. Let $B\subset\Z^E$ be the
lattice of differences of integral vertex potentials, left minus
right. The product formulas make the absolute windings of the
$F_m$ such edge differences, with the winding on the right taken
with a minus sign and both constant vertices assigned zero.

Every element of $B$ has alternating sum zero on each cycle.
Conversely, the edge differences on a spanning forest determine
potentials up to an additive constant per component. The cycle
equation for each edge outside the forest ensures that its
difference is correct as well. Hence $B$ has rank $v-c$. To
realize a prescribed vector in $B$ up to a common translation,
subtract the potential at $0_L$ from all left potentials and the
one at $0_R$ from all right potentials. The edge differences
change by the same integer. Lemma~\ref{indep} realizes the
remaining potentials with the indicated signs, since the removed
zeros in $\Omega$ are precisely the union of the vertex zero sets.
Subtracting the reference edge cancels the translation.

The constant edge vector belongs to $B$. Imposing $w_o=0$ removes
one rank. The cycle equations and $w_o=0$ are integral homogeneous
equations, so their solution lattice is saturated. In particular,
its image modulo $n$ has order $n^{r_0}$. Continuation of each
chosen root around $\gamma$ multiplies it by
$\exp(2\pi\ii w_m(\gamma)/n)$. The action of this image on the
choices of roots is free. Each orbit gives a connected component
of the root cover. The kernel of the action defines a connected
cover of index $n^{r_0}$, and the subgroup of any connected cover
with single-valued roots is contained in that kernel. This proves
the assertions on degrees and components.
\end{proof}

\begin{corollary}
All multiplicative identities among the $F_m/F_o$ with integer
exponents are generated by the alternating cycle products and
$F_o/F_o=1$.
\end{corollary}
\begin{proof}
Each cycle product is one by Table~\ref{graph}. A relation on
ratios gives exponents on the $F_m$ with total sum zero. Its
winding vanishes on $B$ by the theorem and translation invariance.
For each edge outside a spanning forest, subtract a multiple of
its alternating fundamental cycle to remove its coefficient.
The remaining coefficients vanish since differences on forest
edges are arbitrary.
\end{proof}

\section{Comparisons within classes}\label{partition}

Let $\PP$ partition $E$ into $b$ nonempty classes. We now observe
only ratios within a class. The map $J:\Z^b\to\Z^E$ repeats a
class value on every edge in that class. Define
\[
 A_\PP=\Z^E/J\Z^b,\qquad L_\PP=(B+J\Z^b)/J\Z^b.
\]
Choosing one reference edge per class identifies $A_\PP$ with
$\Z^{|E|-b}$ by differences. Theorem~\ref{main} identifies
$L_\PP$ with the image of the winding homomorphism in these
coordinates.

Choose a spanning forest and form the matrix $Z$ whose rows are
the alternating signs on the fundamental cycles, zero elsewhere,
with sign $+1$ on the edge outside the forest. There are
$g=|E|-v+c$ such rows. Put $H=ZJ$.

\begin{proposition}\label{smith}
One has
\begin{equation}\label{presentation}
 A_\PP/L_\PP\simeq\Z^g/H\Z^b,\qquad
 r_\PP:=\rank L_\PP=v-c-b+\rank H.
\end{equation}
Let $d_1,\ldots,d_{r_\PP}$ be the positive Smith factors of the
inclusion $L_\PP\subseteq A_\PP$, including ones. The degree of the
minimal connected cover for the within-class $n$th roots is
\begin{equation}\label{degree}
 |G_\PP(n)|=\prod_{i=1}^{r_\PP}\frac{n}{\gcd(n,d_i)},\qquad
 G_\PP(n)=\operatorname{im}(L_\PP\longrightarrow A_\PP/nA_\PP).
\end{equation}
The $d_i>1$ are exactly the nonunit positive Smith factors of $H$.
\end{proposition}
\begin{proof}
The columns of $Z$ outside the forest form the identity matrix,
and $\ker Z=B$. Passing to the quotient by $J\Z^b$ gives
\eqref{presentation}. The torsion in the two presentations is
the same. In Smith coordinates each generator $d_i e_i$ of
$L_\PP$ gives a cyclic group of order $n/\gcd(n,d_i)$ modulo $n$.
The covering argument of Theorem~\ref{main} applies to this image.
\end{proof}

Fix $n\ge2$. We say that within-class $m$th roots recover the
unrestricted $n$th roots if two loops with identical multipliers
on the former have identical multipliers on the latter. Let
$e$ be the exponent of $\Tor(A_\PP/L_\PP)$, with $e=1$ for trivial
torsion. Write $v_\ell$ for the $\ell$-adic valuation.

\begin{theorem}\label{recover}
If $r_\PP<r_0$, no order $m$ suffices. If $r_\PP=r_0>0$, the
admissible orders are precisely the multiples of
\begin{equation}\label{minimal}
             m_{\min}=n\prod_{\ell\mid n}\ell^{v_\ell(e)},
\end{equation}
where the product runs over primes. For $r_0=0$ the unrestricted
root multipliers are trivial.
\end{theorem}
\begin{proof}
Write $L_0\subseteq A_0$ for the lattices of the one-class partition.
Then $L_0$ is saturated and maps onto $L_\PP$. If the rank drops,
the kernel contains a primitive element of $L_0$, since the target
is free abelian. Such an element is nonzero modulo $nA_0$ for every
$n\ge2$. If the rank is preserved, the map is an isomorphism.
Using the Smith basis of $L_\PP$ as a basis of $L_0$, triviality
of all within-class $m$th root multipliers is equivalent to
\[
              \frac{m}{\gcd(m,d_i)}\mid x_i
                   \qquad(1\le i\le r_\PP)
\]
for the coordinates $x_i$ of a winding vector. The unrestricted
multipliers are trivial exactly when $n\mid x_i$ for every $i$.
Thus recovery requires and suffices that $n\mid m/\gcd(m,d_i)$
for each $i$. Taking prime valuations gives \eqref{minimal}, since
$e=\lcm_i d_i$.
\end{proof}

\begin{corollary}[Minimal number of centres]\label{small}
Suppose $|E|\le4$, $n\ge2$ and $r_0>0$. Recovery is possible
with least order strictly greater than $n$ if and only if the graph,
apart from isolated vertices, is a four-cycle, the two classes pair
opposite edges of that cycle, and $n$ is even. In this case the
least order is $2n$.
\end{corollary}
\begin{proof}
If there is no four-cycle, the underlying simple bipartite graph
is a forest, since there are at most four edges. The only fundamental
cycles are parallel pairs. Each row of $H$ is zero or a difference
of two coordinate vectors. Every square minor is $0$ or $\pm1$.
Indeed, expand along a row with at most one nonzero entry, or
observe that the row sums of the square submatrix all vanish.
Proposition~\ref{smith} gives $e=1$, so Theorem~\ref{recover}
excludes a strict increase.

A four-cycle uses all four edges and gives $r_0=2$. Preserving
rank requires $4-b\ge2$. One class leaves the observations
unrestricted. For two classes the single row of $H$ has the form
$(a,-a)$, where $a$ is the sum of the alternating edge signs in
the first class. The rank drops for $a=0$, and $|a|=1$ gives
$e=1$. The remaining case $|a|=2$ occurs exactly when each class
consists of opposite edges. Then $e=2$ and the rank is preserved.
Formula~\eqref{minimal} gives the assertion.
\end{proof}

In the example of \eqref{twoobs}, the rows of the rectangle
correspond to left vertices and the columns to right vertices.
For the partition modulo five, target orders $2,3,6$ require
minimum observation orders $4,3,12$, respectively.
Here four counts the edges of a cycle. In the three-direction
line-sum problems of \cite{Torsion,Joint}, four counts positions,
and the vanishing result for at most three positions follows
from a Vandermonde determinant.

\section{Monodromy at integer punctures}\label{connection}

Let $h$ be a positive integer. In this section assume that each
$m\in E$ has $m-h$ and $m+h$ prime. Partition $E$ by the residues
$[m]$ modulo a positive integer $M$. We give two realizations of
the comparisons above. Put $b_t(j)=0$ for $j=1$ and primes, and set
\[
 B_t(z)=\sum_{j\ge1} b_t(j)
       \left(\frac1{z-j}+\frac1{z+j}\right),\qquad
 B_\pm(z)=B_0(z\pm h),\qquad
 A_r(z)=\frac{\pi}{M}\cot\frac{\pi(z-r)}{M}.
\]
For a compact subset of $\C\setminus\Z$ and $|\Im t|\le\delta<1$,
the paired term for a factorization $j=ab$ is
$O((ab)^{-2+\delta})$. Thus the kernel is holomorphic in both
variables there. Consider the system on $\C\setminus\Z$ with
one upper coordinate $U_r$ per residue class,
\begin{equation}\label{system}
 \begin{aligned}
  2\pi\ii U_r'&=A_rY_2,\\
  2\pi\ii Y_2'&=-B_-Y_2+B_tY_3,\\
  2\pi\ii Y_3'&=-(B_-+B_+)Y_3 .
 \end{aligned}
\end{equation}
The prime condition makes both $B_\pm$ regular at $m$.
For $M\mid M'$ the linear map adding the upper coordinates
above each class modulo $M$ and preserving the lower two
coordinates takes solutions at $M'$ to solutions at $M$. This
follows by logarithmic differentiation of the sine multiplication
formula. For $M=\lcm(1,\ldots,D_*)$ with $D_*\ge8$ and $t=0$, retaining the upper coordinate $r=1$ and the
two lower ones gives the system of \cite[\S5.1]{Hao} at the
corresponding modulus.

Fix a common ordinary base point and an access path to each
puncture. Let $T_m$ denote continuation along the path, around a
small positive circle and back along the reversed path. Put
$N_m=T_m-I$. For proportional nonzero matrices $P,Q$, write
$P/Q$ for the scalar satisfying $P=(P/Q)Q$.

\begin{proposition}\label{products}
For $a,i,j\in E$ and $t\in\Omega$, the matrices $N_aN_j$ and
$N_aN_i$ are proportional and nonzero. Their ratio at $t$
divided by its value at zero equals $F_j(t)/F_i(t)$.
The same normalized ratio arises from $N_iN_j$ and $N_jN_i$
when $[i]=[j]$. For distinct classes the latter two products
are linearly independent.
\end{proposition}
\begin{proof}
Along each path define
$f_\pm(z)=\exp(-\int B_\pm\,\dd z/(2\pi\ii))$, taking initial value
one. Substitute $Y_2=f_- y_2$, $Y_3=f_-f_+y_3$. The transformed
system is strictly upper triangular with adjacent coefficients
$A_r f_-$ and $B_t f_+$ after multiplication by $2\pi\ii$.
The $f_\pm$ are single-valued near the chosen puncture and return
to one at the base point. In each first integral the access path
cancels its reverse. Taking residues gives
\[
 N_m(U,y_2,y_3)=(u_m y_2 e_{[m]}+W_m y_3,v_m y_3,0),\qquad
 u_m=f_-(m),\quad v_m=b_t(m)f_+(m)
\]
for some vector $W_m$. Here $e_{[m]}$ is the corresponding upper
coordinate vector. Consequently
\[
 N_aN_j(U,y_2,y_3)=(u_a v_j y_3 e_{[a]},0,0).
\]
In both comparisons normalization at zero cancels all the
path factors. The two distinct coordinate directions prove the
last assertion.
\end{proof}

The first comparison preserves all ratios under refinement. Only
the second, which exchanges the order of two factors, imposes
the partition restriction. Simultaneous conjugation of the
matrices preserves these scalar ratios. The parameter loops in
\eqref{wind} lie in the $t$-plane, whereas the matrices in
Proposition~\ref{products} come from loops in the $z$-plane.

\section{Arithmetic examples}\label{examples}

Write $M_d=\lcm(1,\ldots,d)$. In both examples we start with
centres congruent to one modulo $M_8=840$ and keep all those
centres as the modulus increases.

\subsection{A family with repeated constant edges}
Let $h=12$ and take all composite $m=840j+1$ with
$1\le j\le964$ for which $m\pm12$ are both prime. The counts by
multiset of prime exponents are
\[
\begin{array}{c|rrrrrr}
 \text{exponents}&(2)&(1,1)&(4)&(1,1,1)&(1,1,1,1)&(2,1,1)\\ \hline
 \text{count}&5&50&1&16&1&1 .
\end{array}
\]
The five prime squares are $841,1681,19321,143641,241081$.
These counts can be obtained by forming a smallest-prime-factor
table up to $840\cdot964+13$ and factoring each retained centre.
The five prime squares give parallel edges. Each other edge introduces a new
vertex joined to a constant vertex. Hence $v=71$, $c=1$ and
$r_0=69$. The square-root cover has sixteen components of
degree $2^{69}$ each.

\subsection{A multiplicative orbit}
Suppose that $p,q_0,\ldots,q_{L-1}$ are distinct primes, $L\ge2$.
Use the $2L$ centres
\[
             B_j=pq_j,\qquad C_j=p^3q_j \qquad(0\le j<L).
\]
Here the capital letters with index $j$ denote integers.
Assume that $g=p^2$ is a unit of order $L$ modulo $M$ and
$B_j\equiv g^j\bmod M$. Then $C_j\equiv g^{j+1}\bmod M$.
Let $M'\mid M$ and let $s$ denote the order of $g$ modulo $M'$.
The resulting partition $\PP$ has $s$ classes.

\begin{proposition}\label{orbit}
At every such $M'$ the winding lattice has rank $L$ and its
positive Smith factors are $L-1$ ones and $s$. In particular
\[
                |G_\PP(n)|=\frac{n^L}{\gcd(n,s)} .
\]
\end{proposition}
\begin{proof}
Let $x$ be the winding of $U(p,3)$ and $y_j$ that of $C(p,q_j)$.
All these integers are independently realizable by
Lemma~\ref{indep}. The absolute windings on $B_j,C_j$ are
$y_j,x+y_j$. A common translation of the $y_j$ is invisible
to every comparison. The unrestricted rank is $L$, since $x$
and all $y_j-y_0$ can be read.

In each class use $B_a$, $0\le a<s$, as the reference. Retain
the following $L$ coordinates of $A_\PP$ given by
\[
 d_j=y_j-y_{j\bmod s}\quad(s\le j<L),\qquad
 w_a=x+y_a-y_{(a+1)\bmod s}\quad(0\le a<s).
\]
The remaining comparisons of each $C_j$ to its reference equal
$w_{j\bmod s}+d_j$ for $j\ge s$. They can be eliminated by
integer row operations. The retained coordinates satisfy
$\sum_a w_a=sx$. Conversely, if this sum is divisible by $s$,
it determines $x$, and the differences recover $y_0,\ldots,y_{s-1}$
up to a constant. Each other $y_j$ can then be chosen to give
the prescribed $d_j$. The single congruence on the sum has
cyclic quotient of order $s$. This proves the claim.
\end{proof}

\subsection{A sharp order of thirty-six}
Take $h=60$, $p=461$, $L=6$ and $M=M_{13}=360360$.
The following table gives the primes and least nonnegative
residues modulo $M$. In particular $B_j\equiv (p^2)^j\bmod M$
and $C_j\equiv (p^2)^{j+1}\bmod M$.
\[
\begin{array}{c|r|rr}
 j&q_j&B_j\bmod M&C_j\bmod M\\ \hline
 0&1874777981&1&212521\\
 1&959999501&212521&175561\\
 2&1347700661&175561&166321\\
 3&1110482141&166321&73921\\
 4&4614687461&73921&231001\\
 5&633356261&231001&1
\end{array}
\]
All twenty-four integers $B_j\pm60,C_j\pm60$ are prime.
For $8\le d\le15$, the modulus $M_d$ divides $M$.
The order of $g=212521$ is one at $d=8$, three for
$9\le d\le12$ and six for $13\le d\le15$. By
Proposition~\ref{orbit} and Theorem~\ref{recover}, the least
orders recovering unrestricted
sixth roots are $6,18,36$ in these three ranges.

A loop exhibiting the loss at $d=13$ is given by $x=1$, $y_j=j$.
Then $(w_0,\ldots,w_5)=(0,0,0,0,0,6)$. Every within-class sixth
root returns to its initial value, while a sixth root of
$F_{C_0}/F_{B_0}$ acquires a primitive sixth root of unity.
Repeating the loop $m/\gcd(m,6)$ times gives trivial within-class
$m$th root data. The unrestricted sixth-root multiplier in this
example is trivial precisely when $36\mid m$.

At $M_{16}=720720$ the only pairs still in the same class are
$C_j,B_{(j+1)\bmod 6}$ for $j=1,2,3,5$. Thus only four of the
previous six $w_j$ survive. Any four values extend to a vector
with sum divisible by six, so the rank is now four. For an explicit loop at this level choose
\[
 x=1,\qquad (y_0,\ldots,y_5)=(0,1,2,3,4,-1).
\]
Lemma~\ref{indep} realizes these windings. In the six comparison
coordinates at level $13$ they give
\[
 (w_0,\ldots,w_5)=(0,0,0,0,6,0).
\]
Only $w_4$ is nonzero, and its pair has separated by level $16$.
All four surviving integer windings therefore vanish. Yet
$\wind_\gamma(F_{C_0}/F_{B_0})=x=1$, so a sixth root of this
ratio acquires the multiplier $\exp(2\pi\ii/6)$. The constant loop
has the same within-class data and multiplier one on this ratio.
No root order can distinguish these loops using the retained
comparisons. Finer partitions preserve this failure.

\section*{Computational supplement}
The directory \texttt{anc/} contains two Python scripts with their
text outputs. Both use the standard library.
The script \texttt{check.py} verifies the factorization patterns of
the $74$ centres, the prime neighbours of the twelve centres and
the Smith factors at levels $8$ through $19$.
The script \texttt{check\_examples.py} verifies the identities
for the four centres by comparing multisets of rational frequency
ratios. It checks recovery for $2\le n\le12$ and $1\le m\le2n$,
and tests every pair among the twelve centres at level $16$.
The proofs of the general statements are independent of these finite
checks.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on divisor phases and joint winding numbers in the series Complex Geometry of Integers. His question about the repeated occurrence of four integers prompted the classification of the smallest configurations that require a higher root order for recovery.

OpenAI's ChatGPT and Codex assisted with the proofs, including the four-centre classification, the explicit loop at level 16 and the verification programs. AI tools generated most of the English manuscript.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}